\documentclass[11pt,a4paper,oneside,reqno]{amsart}
\usepackage[margin=26mm,headheight=15pt,headsep=15pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,url,needspace}
\DeclareMicrotypeSet[expansion]{bodytext}{encoding=T1,family=rm*,size=normalsize}
\UseMicrotypeSet[expansion]{bodytext}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={An approach to Beal's conjecture via upper and lower bounds},pdfauthor={Zhong-Peng Zhou}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{computation}[theorem]{Computation}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\file}[1]{\texttt{#1}}
\numberwithin{equation}{section}
\title[An approach to Beal's conjecture via upper and lower bounds]{An approach to Beal's conjecture\\
via upper and lower bounds}
\author{Zhong-Peng Zhou}
\date{}
\begin{document}
\begin{abstract}
We consider the generalized Fermat equation $x^r+y^s=z^p$ for primes
$p\ge7$ and $(r,s)=(3,4),(3,5),(3,7)$ or $(4,5)$.
Assuming explicit upper bounds and height inequalities with local correction
terms from inter-universal Teichm\"uller theory, we show that none of these
equations has a non-trivial primitive integer solution.
For $p\ge11$, bounds for the odd part of $z$ and a valuation estimate
leave only $(4,5,p)$ with $p=11,13,17,19,23$.
We use the local correction terms to construct a finite list of candidates
for each exponent.
The list for $p=23$ is empty, and a congruence sieve
eliminates the candidates for the other four primes.
For $(4,5,7)$ we use two isogenous elliptic curves to obtain a height
bound incompatible with a known lower bound.
Under an additional hypothesis on the reduction of signatures, these
results imply Beal's conjecture.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Beal's conjecture asserts that, for integers $r,s,t\ge3$, the equation
\[
             x^r+y^s=z^t
\]
has no non-trivial primitive solution in integers.
Here a solution is \emph{non-trivial} if $xyz\ne0$ and \emph{primitive}
if $\gcd(x,y,z)=1$. In a primitive solution the bases are pairwise coprime,
since a prime dividing two of them must divide the third.

This is equivalent to the usual formulation with positive bases when
we consider all signatures $(r,s,t)$ together. Indeed, of the three
nonzero terms $x^r,y^s,-z^t$ with sum zero, one has sign opposite to
the other two. Its absolute value is the sum of the other two absolute values. We thus obtain
a solution in positive integers, possibly with the exponents permuted.

If $d\mid r$, writing $x^r=(x^{r/d})^d$ replaces $r$ by $d$ without
changing the value of the term or the prime divisors of its base.
For primitive solutions with $|x|,|y|,|z|>1$, the reduction in
\cite[Theorem~1.2(2)]{upper} leaves four families with an integer
exponent $n\ge7$. By taking suitable divisors before applying this
reduction, we may take $n$ to be prime, as we show in the proof of
Corollary~\ref{cor:beal}. We therefore study
\begin{equation}\label{eq:four}
 x^r+y^s=z^p,\qquad
 (r,s)\in\{(3,4),(3,5),(3,7),(4,5)\},\qquad p\ge7\ \text{prime}.
\end{equation}
We allow signed bases so that we can put the powers in this order.

For $p\ge11$ we compare bounds for the odd part of $z$.
Write $|z|=2^a w$ with $a\ge0$ and $w$ positive and odd.
The estimates in \cite{upper} bound both $|z|$ and $w$ (denoted
there by $z_2$) from above. The lower bounds in \cite{lower} apply to $w$ itself. Thus disjoint ranges for $w$ exclude every $a$ at once.
Where the ranges overlap, we use the prime factorization of $w$ to
bound the other coordinates.

\begin{theorem}\label{thm:four}
Assume the following.
\begin{enumerate}
\renewcommand{\theenumi}{\alph{enumi}}
\renewcommand{\labelenumi}{\textup{(\theenumi)}}
\item\label{hyp:bounds} The upper bounds for exponents, heights and valuations
in \cite[Theorems~4.1 and~6.1, Corollary~4.3 and Propositions~6.3--6.5]{upper}
hold in their stated ranges.
\item\label{hyp:height} The height inequalities with local correction terms in
\cite[Corollary~3.3]{upper} hold in the cases specified in Appendix~\ref{app:cover}.
For the curves, fields and auxiliary primes in Section~\ref{sec:seven}, the initial
data in \cite[Proposition~2.6]{upper} exist and inequality~(7) of
\cite[Corollary~2.7]{upper} holds.
\end{enumerate}
Then \eqref{eq:four} has no non-trivial primitive integer solution.
\end{theorem}

\Needspace{5\baselineskip}
The reduction of signatures is needed only for the following consequence.

\begin{corollary}\label{cor:beal}
Assume hypotheses \textup{(\ref{hyp:bounds})} and \textup{(\ref{hyp:height})}
of Theorem~\ref{thm:four}, together with the reduction of signatures in
\cite[Theorem~1.2(2)]{upper}. Then Beal's conjecture holds.
\end{corollary}
\begin{proof}
Suppose that $x^r+y^s=z^t$ is a counterexample with positive bases.
Then $z\ge2$. If both summands were $1$, we would have $z^t=2$.
If just one were $1$, the other summand and $z^t$ would be consecutive
perfect powers greater than one. By Mih\u{a}ilescu's theorem~\cite{Mih}
they would be $8$ and $9$, respectively, whereas $9$ is not a $t$-th
power for $t\ge3$. Thus all three bases exceed one.

Replace each exponent by an odd prime divisor if it has one, and by
$4$ otherwise. This is possible since a power of two greater than two
is divisible by four. The new bases are positive powers of the old
ones, so they still exceed one and are pairwise coprime. Fermat's last theorem excludes $(3,3,3)$.
The sum of the reciprocals of the new exponents is therefore at most
$1/3+1/3+1/4<1$.

We may now apply \cite[Theorem~1.2(2)]{upper} to this signature.
By the definition of reduction in \cite[\S8.3]{upper}, the exponent
$n\ge7$ in the resulting family divides one of the three exponents
just chosen. It cannot divide $4$, so it is itself an odd prime $p$.
The other two exponents form one of the pairs in \eqref{eq:four}.

It remains to put the terms on the prescribed sides of the equation.
Write the three signed powers with sum zero. If a fourth power occurs,
reverse all signs if necessary to make its coefficient positive.
All other exponents are odd, so we can absorb signs into their bases
and write the equation in the form \eqref{eq:four}.
This contradicts Theorem~\ref{thm:four}.
\end{proof}

For $p\ge11$ the comparison in Section~\ref{sec:compare} leaves five
intervals for $w$, all for $(r,s)=(4,5)$. The remaining argument has
two parts. In Section~\ref{sec:sieve} we show that no entry in the lists
of candidates can give a solution. The more involved task is to prove
that every solution would occur in the lists. We give this proof in
Appendix~\ref{app:cover}. Section~\ref{sec:seven} treats $p=7$, for
which the upper bounds used in the comparison do not apply.

\Needspace{6\baselineskip}
\smallskip\noindent\textbf{Programs and data.}
The repository~\cite{code} contains the programs, the five lists of
candidates and the results of the computations. The file \file{README.md}
gives instructions for reproducing them.

\smallskip\noindent\textbf{Use of AI.}
The author proposed comparing the upper and lower bounds, questioned
individual steps in the arguments and asked for alternative proofs.
Generative AI developed the proofs in discussion with the author,
drafted and revised the entire manuscript, and wrote all the accompanying code.

\section{Bounds for the odd part of \texorpdfstring{$z$}{z}}\label{sec:compare}

All logarithms are natural. For a prime $q$ we normalize $v_q$ by $v_q(q)=1$.

\begin{proposition}\label{prop:intervals}
Assume hypothesis \textup{(\ref{hyp:bounds})} of Theorem~\ref{thm:four}.
If \eqref{eq:four} has a non-trivial primitive solution with $p\ge11$, then
$(r,s)=(4,5)$, $p\in\{11,13,17,19,23\}$ and $w$ lies in the corresponding
interval in Table~\ref{tab:rows}.
\end{proposition}

\begin{proof}
By \cite[Lemma~1.2]{lower}, $|x|,|y|,|z|>1$.
For $r=3$, write the equation as $-y^s+z^p=x^3$ and apply
\cite[Propositions~6.3--6.5]{upper}. For $(r,s)=(4,5)$ use
\cite[Corollary~4.3]{upper}. In each case we obtain
\[
                      p\le P,\qquad p\log w<C,
\]
with $P$ and $C$ as in Table~\ref{tab:compare}. In the last four columns
we count primes for each pair $(r,s)$. We apply the valuation test
for $(3,7)$ before comparing sizes, so each exclusion is counted once.

\begin{table}[ht]
\centering\small
\caption{Bounds and exclusions for primes $11\le p\le P$.}\label{tab:compare}
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
 & & \multicolumn{3}{c}{$C$ in $p\log w<C$} & & \multicolumn{2}{c}{Excluded by} &\\
\cmidrule(lr){3-5}\cmidrule(lr){7-8}
$(r,s)$&$P$&$p=11$&$p=13$&$p\ge17$&Total&Size&Valuation&Remaining\\
\midrule
$(3,4)$&87&251.106&219.591&216.369&19&19&0&0\\
$(3,5)$&264&280.26&266.74&268.57&52&52&0&0\\
$(3,7)$&184&213.499&194.148&172.213&38&15&23&0\\
$(4,5)$&73&149.73&140.55&136.67&17&12&0&5\\
\midrule
\multicolumn{5}{r}{Total}&126&98&23&5\\
\bottomrule
\end{tabular}
\end{table}

Let $U(p,C)$ be the largest positive odd integer satisfying
$p\log U(p,C)<C$. Since $w$ is odd, we have $w\le U(p,C)$.
For a group of primes, the smallest $p$ and the largest $C$ give a common
upper bound. We compare these bounds with
\cite[Theorem~1.1(ii) and Table~1]{lower}.

\smallskip\noindent\textit{The pairs $(3,4)$ and $(3,5)$.}
For $(3,4)$ we have $w>10^{10}$, whence
$p\log w>110\log 10>251.106$.
For $(3,5)$ the prime $p$ is at most $263$, so the lower bound
$w>2\cdot10^{12}$ applies throughout the range. Yet
$w\le U(11,280.26)=116\,153\,893\,647$.

\smallskip\noindent\textit{The pair $(3,7)$.}
Here \cite[Theorem~1.1(ii)]{lower} gives more than a lower bound on $w$.
It supplies a prime $q\ge5$ dividing $w$. Since $q\nmid y$,
\cite[Theorem~6.1]{upper} gives
\[
             p\le p\,v_q(z)=v_q(y^7z^p)\le69.
\]
This excludes the $23$ primes with $67<p\le184$.
For $p=11,13$ we have $w\ge w/3^{v_3(w)}>10^{10}$, and for $p=17,19$
we have $w>10^6$. In order of increasing $p$, the four upper endpoints are
$268\,671\,499$, $3\,061\,639$, $25\,087$ and $8\,637$.
For $23\le p\le67$, \cite[Proposition~7.10]{lower} gives $w>B_p$.
In each case $B_p$ equals the upper endpoint shown below.
\[
\begin{array}{c|rrrrrrrrrrr}
 p&23&29&31&37&41&43&47&53&59&61&67\\ \hline
 U(p,172.213)&1785&379&257&105&65&53&39&25&17&15&13
\end{array}
\]
The strict inequality in the lower bound excludes the endpoint itself.

\smallskip\noindent\textit{The pair $(4,5)$.}
Here $w\ge227$. For $p\ge29$ this contradicts
$w\le U(29,136.67)=111$.
For $p=11$ and $13$ we have the stronger bounds $w\ge5001$ and
$w>1000$, respectively. Taking the least odd integer allowed by each
lower bound and the greatest one allowed by $p\log w<C$ gives the
five closed intervals in Table~\ref{tab:rows}.

For each of the $126$ entries of \file{comparison.csv}, the program
\file{compare.py} verifies the two strict inequalities
\[
                 p\log U<C<p\log(U+2).
\]
It uses the rational bounds for logarithms in Appendix~\ref{app:cover}
directly, without rounding the endpoints to a fixed decimal precision. This distinguishes
adjacent odd integers even at the largest endpoints.
\end{proof}

\section{A congruence sieve for the five intervals}\label{sec:sieve}

It remains for $p\ge11$ to consider
\begin{equation}\label{eq:main}
 x^4+y^5=z^p,\qquad xyz\ne0,\qquad \gcd(x,y,z)=1,
\end{equation}
with $p$ and $w$ as in Table~\ref{tab:rows}.
We may replace $x$ by $|x|$, but must allow both signs of $y$ and $z$.
There are $431\,718$ pairs $(p,w)$.
Even for one such pair we must bound $a$ in $z=\pm2^a w$.
Moreover, fixing $z$ alone gives no immediate bound on $x$ or $|y|$
when $y<0$, since the two powers on the left can nearly cancel.

Appendix~\ref{app:cover} bounds $a$ and then $|y|$ for each $z$.
This bounds $x$ as well, since $x^4\le |z|^p+|y|^5$.
We can therefore enumerate whichever coordinate gives fewer candidates.
Proposition~\ref{prop:cover} proves that the resulting lists cover every
solution.

\begin{table}[!ht]
\centering\small
\caption{Closed intervals for $w$ and the resulting lists before sieving.}\label{tab:rows}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & Interval & Odd integers & Progressions & Indices\\
\midrule
11 & $[5\,001,815\,713]$ & $405\,357$ & $17\,688$ & $16\,158\,149\,889\,869$\\
13 & $[1\,001,49\,589]$ & $24\,295$ & $2\,650$ & $1\,115\,831\,096\,166$\\
17 & $[227,3\,099]$ & $1\,437$ & $333$ & $269\,545\,891\,455$\\
19 & $[227,1\,329]$ & $552$ & $4$ & $6$\\
23 & $[227,379]$ & $77$ & $0$ & $0$\\
\midrule
 & Total & $431\,718$ & $20\,675$ & $17\,543\,526\,877\,496$\\
\bottomrule
\end{tabular}
\end{table}

\Needspace{6\baselineskip}
A row $(z,g,A,D,N)$ in the file for $p$ in \file{lists/} specifies the
progression $A+Di$ for integers $0\le i<N$, where $D,N>0$.
It lists values of $x$ if $g=4$ and of $y$ if $g=5$.
The last column of Table~\ref{tab:rows} is the sum of the lengths $N$
for the indicated $p$. No progression remains for $p=23$.

For a given row put $h=9-g$. The other coordinate must have $h$-th power
\begin{equation}\label{eq:remainder}
                         R(i)=z^p-(A+Di)^g .
\end{equation}
Modulo each prime $q$, an integral $h$-th power must lie in the set
\[
                   P_h(q)=\{j^h\bmod q:0\le j<q\}.
\]
We choose $q\equiv1\pmod h$ because
then the nonzero elements of $P_h(q)$ form a subgroup of index $h$
in $\mathbb F_q^\times$. We include zero to allow for a coordinate
divisible by $q$.

\begin{computation}\label{comp:rows}
For every row and every integer $0\le i<N$, there is a prime $q<600$
with $q\equiv1\pmod h$ for which $R(i)\bmod q\notin P_h(q)$.
\end{computation}

\begin{proof}[Verification]
For example, the four rows of \file{lists/19.txt} all have $g=4$.
The first three have $z=-319$ and length one, with
$x=526\,757\,805\,201$, $22\,998\,008\,687$ and $572\,753\,822\,575$,
respectively. The fourth has
$z=231$ and $x=168\,716\,246\,334+2i$ for $0\le i<3$.
Reducing the six candidates modulo $31$ in file order gives
\[
\begin{array}{c|rrr|rrr}
 x&17&30&15&5&7&9\\
 z^{19}&11&11&11&7&7&7\\ \hline
 z^{19}-x^4&4&10&9&2&24&18
\end{array}
\]
None of the six remainders belongs to $P_5(31)=\{0,1,5,6,25,26,30\}$.
Thus a single prime excludes this entire list.

For the longer lists we can test many indices at once.
Since $R(i)\bmod q$ depends only on $i\bmod q$, we can discard an
entire residue class as soon as one representative fails the test.
For each row the function \file{check} in \file{verify.cpp} tabulates
the allowed index classes for each prime. If no class is allowed, the row is excluded.
If every class is allowed, we skip that prime.

The function \file{visit} applies the remaining tests in increasing
order of $q$. At any stage the indices under consideration have the form
$i=u+Mj<N$ with $j\ge0$ and $0\le u<\min(M,N)$, initially $(u,M)=(0,1)$.
For the next prime $q$, write $j=r+qk$ with $0\le r<q$ and $k\ge0$.
This gives a disjoint partition into progressions
\[
                   i=(u+Mr)+(Mq)k<N.
\]
Every index in such a progression has the same residue modulo $q$.
We retain a nonempty progression precisely when $u+Mr$ passes the test.
If $Mq\ge N$, each progression has at most one index. In this case
we test the indices individually against $q$ and all subsequent primes.
Any index passing every test would stop the computation and be reported.

The program reduces signed inputs digit by digit, so residue products
are less than $600^2$. It checks that $0<N<2^{48}$ and forms $Mq$
only if $M\le\lfloor(N-1)/q\rfloor$. Hence $M\le N$ and the loop
bounds and updated indices are less than $2N$. Each file accounts for
fewer than $17\,688\cdot2^{48}<2^{63}$ indices. The signed 32-bit
arithmetic for residues and 64-bit arithmetic for indices and counts
therefore suffice.

The run recorded in \file{records/sieve.txt} accounts for all the rows
and indices in Table~\ref{tab:rows}. No index passed every test.
\end{proof}

\Needspace{7\baselineskip}
\begin{theorem}\label{thm:search}
Assume the upper bounds and the height inequalities with local correction
terms specified in Proposition~\ref{prop:cover}.
Then \eqref{eq:main} has no solution with $p$ and $w$ as in
Table~\ref{tab:rows}.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:cover}, a solution gives a row and an index in
the corresponding list. This already excludes $p=23$. For any of the
other four primes, \eqref{eq:main} implies that $R(i)$ is an integral
$h$-th power. Its residue would belong to $P_h(q)$ for every prime $q$,
contrary to Computation~\ref{comp:rows}.
\end{proof}

\Needspace{10\baselineskip}
\section{The exponent seven}\label{sec:seven}
For $p=7$, Theorem~1.1(i) of \cite{lower} excludes the first three signatures in \eqref{eq:four}.
For $(4,5,7)$ it gives a lower bound for the larger of $|y|^5$ and $|z|^7$, together with divisibility conditions on the even coordinate.
The upper bounds in \cite[Corollary~4.3]{upper} require $p\ge11$.
We use the prescribed divisors to bound the contribution of each
prime to the sum in \cite[(7)]{upper}.

\begin{theorem}\label{thm:457}
Assume the valuation bounds of \cite[Theorem~4.1(i)]{upper}.
For the curves, fields and auxiliary primes used here, assume that the
initial data in \cite[Proposition~2.6]{upper} exist and that the height
inequality with local correction terms in \cite[Corollary~2.7, (7)]{upper} holds.
Then $x^4+y^5=z^7$ has no non-trivial primitive integer solution.
\end{theorem}

\begin{proof}
Suppose that $(x,y,z)$ is such a solution and put
\[
 A=|x|^4,\qquad B=|y|^5,\qquad C=|z|^7,\qquad T=\max\{B,C\}.
\]
By \cite[Theorem~1.1(i)]{lower}, $y$ is odd, $\log T>124$, and
\[
\begin{aligned}
 2\mid z &\ \Longrightarrow\ D_z\mid z, & D_z&=2\cdot3\cdot11\cdot29\cdot41\cdot59\cdot71\cdot151,\\
 2\mid x &\ \Longrightarrow\ D_x\mid x, & D_x&=2\cdot3\cdot11\cdot31.
\end{aligned}
\]
Exactly one of $x,z$ is even.
If $z$ is even, then $D_z^7\le C\le A+B\le2AB$.
We will bound $AB$ from above, using the fact that none of the primes dividing $D_z$ divides $AB$.
If $x$ is even, we will bound $T$ itself.
For this we use a second elliptic curve whose $j$-invariant has larger denominator orders at the primes dividing $T$.

At each prime $q$ we call a triple $(v_q(A),v_q(B),v_q(C))$ \emph{admissible} if it satisfies the following necessary conditions.
The entries are nonnegative multiples of $4,5,7$, respectively, and at most one is positive, by primitivity.
For even $z$ the third entry is positive at every $q\mid D_z$.
For even $x$ the first is positive at every $q\mid D_x$.
Finally, since all three exponents are at least four, the sum $\nu_q=v_q(ABC)$ satisfies the following bounds from \cite[Theorem~4.1(i)]{upper}.
\begin{equation}\label{eq:caps}
\begin{array}{c|rrrrrr}
 q&2&3&5&7&11,13&\ge17\\ \hline
 \text{Upper bound for }\nu_q&234&73&51&43&35&31
\end{array}
\end{equation}

\smallskip\noindent\textit{The height inequality with local correction terms.}
For an elliptic curve $E$, \cite[Corollary~2.7]{upper} bounds a sum
over primes involving the denominator of $j(E)$. Each correction term
accounts for ramification in the field of $\ell$-torsion points.
We use the same formula in Appendix~\ref{app:cover}.

For $E$ defined over $\Q$, write $h_q(E)$ for the order at $q$
of the reduced denominator of $j(E)$. For the curves in this section
we use the selection of \cite[Proposition~2.6]{upper}. For an auxiliary
prime $\ell$ we select the primes $q\nmid 2\ell$ for which
$\ell\nmid h_q(E)$. Put $m_q=h_q(E)$ at selected primes and $m_q=0$
elsewhere. For a base field $F$ specified below, let $e$ range over
the possible ramification indices at $q$ in $F(E[\ell])/\Q$.
We write $d$ for an upper bound on the valuation of the different,
normalized by $v_q(q)=1$. In this section we take
$d=d^*_q(e)=1-1/e+v_q(e)$.

Put $n=(\ell-1)/2$, $D_\ell=(\ell-3)(\ell+4)$ and $R_\ell=\ell(\ell+5)/D_\ell$.
For $m\ge0$ integral and $1\le j\le n$ write
\[
 a_q(e)=\frac{1+\lfloor e/(q-1)\rfloor}{e},\qquad
 b_q(e)=\max_{i\in\Z_{\ge0}}\bigl(i-q^i/e\bigr),\qquad
 x_j=\frac{j^2m}{2\ell}.
\]
With $U_j=\max\{jd+(j+1)a_q(e),(j+1)v_q(2q)\}$, the correction is
\begin{equation}\label{eq:correction457}
 C_\ell(q,e,d,m)=\frac{24\ell}{D_\ell n}
 \sum_{j=1}^n\bigl(\lceil U_j-x_j\rceil+x_j+(j+1)b_q(e)\bigr).
\end{equation}
In this notation \cite[(7)]{upper} reads
\[
 \sum_q F_{\ell,q}(E)\log q\le6R_\ell\log\pi,\qquad
 F_{\ell,q}(E)=m_q-\max_e C_\ell(q,e,d^*_q(e),m_q).
\]
For each $e$ allowed by the reduction type we first sum over $j$.
We then maximize the sum over $e$. A prime with $m_q=0$ can still
contribute through the correction.

\smallskip\noindent\textit{The first curve.}
Since $16\mid ABC$, we can order and sign the three terms as in \cite[Lemma~3.1]{upper} to obtain a semistable curve $E_0$ over $\Q$ with full rational $2$-torsion.
In the model \mbox{$Y^2=X(X-a_0)(X+b_0)$} of that lemma the
absolute differences of the roots are $A,B,C$. Its denominator orders are
\[
 h_q(E_0)=2k_q,\qquad k_q=\nu_q\ (q\ne2),\qquad k_2=\nu_2-4.
\]
Take $F_0=\Q(i)$ and write $K_0=F_0(E_0[\ell])$.
By \cite[Lemma~3.4 and its proof]{upper}, the ramification index of $K_0$ at an odd $q\ne\ell$ is $\ell/\gcd(\ell,k_q)$, and at $2$ it is $2\ell/\gcd(\ell,k_2)$.
At $\ell$ we allow $\ell-1$ and $\ell(\ell-1)$, and also $\ell^2-1$ in the case of good reduction.

For even $z$ we take $\ell=19$, and for even $x$ we take $\ell=31$.
In both cases semistability gives alternative~(b) of \cite[\S2.1]{upper}.
In the first case the denominator of $j(E_0)$ is divisible by $3$ and
$11$, and in the second by $11$ and $31$. This excludes the four
exceptional values with denominators $1,1,81,125$.
We next check that at least one prime is selected in each case.
For even $z$, $\nu_3$ is a positive multiple of seven at most $73$, so $19\nmid 2\nu_3$.
For even $x$, $\nu_{11}$ is a positive multiple of four at most $35$, so $31\nmid 2\nu_{11}$.
Thus \cite[Proposition~2.6]{upper} applies over the quadratic field $F_0$.

\smallskip\noindent\textit{A second curve for even $x$.}
Fix $T=B$ or $T=C$ according to which is larger, making this choice once for all primes.
Choose the two roots of the cubic for $E_0$ at distance $T$ and translate the third to zero.
Writing the chosen roots as $a,-b$ and putting $c=a+b$, we have $|c|=T$ and $|abc|=ABC$.
On $Y^2=X(X-a)(X+b)$ the quotient by the subgroup generated by $(0,0)$ is
\[
 E'_T:\quad Y'^2=X'^3-2(b-a)X'^2+c^2X',\qquad
 j(E'_T)=-\frac{16(c^2-16ab)^3}{abc^4}.
\]
Indeed, $X'=Y^2/X^2$ and $Y'=-Y(X^2+ab)/X^2$ give a map of degree two with this kernel.
At every odd prime dividing $abc$, the factor $c^2-16ab$ is a unit by coprimality.
At $2$ it is odd since $c$ is odd, and $v_2(ab)=\nu_2$.
Consequently
\[
 h_q(E'_T)=
 \begin{cases}
 4k_q & \text{if }q\mid T,\\
 k_q  & \text{if }q\nmid T.
 \end{cases}
\]
The isogeny thus doubles the orders at the primes dividing $T$ and halves them elsewhere.

The quotient is semistable by isogeny.
The quadratic factor of its cubic has discriminant $-16ab$, so $F_T=\Q(i,\sqrt{-ab})$ contains the full $2$-torsion.
This field is Galois over $\Q$ of degree dividing four.
As $11\cdot31\mid x$, both primes divide the denominator of $j(E'_T)$, and $11$ is selected since $h_{11}(E'_T)=\nu_{11}$.
This verifies \cite[Proposition~2.6]{upper} for $E'_T$ at $\ell=31$, again by alternative~(b).

We now determine the ramification indices for this curve.
The isogeny identifies the two $31$-torsion modules since its degree is prime to $31$.
Hence
\[
 F_T(E'_T[31])=\Q(i,E'_T[62])=K_0(\sqrt{-ab}).
\]
For odd $q\ne31$ the ramification index in the middle field is
$62/\gcd(62,h_q(E'_T))$.
Indeed, at good reduction the index is one.
At multiplicative reduction, after an unramified extension it
suffices to adjoin a $62$nd root of the Tate parameter. The parameter
has valuation $h_q(E'_T)$. Since $q\nmid62$, its unit factor acquires
a $62$nd root over an unramified extension. The denominator of
$h_q(E'_T)/62$ in lowest terms gives the stated index, as in
\cite[proof of Lemma~3.4]{upper}.

At $2$ and $31$ we use the last field description.
At $2$, $v_2(ab)=4v_2(x)$ is even and the unit square classes are generated by $-1$ and $5$.
Since $i\in K_0$ and $\Q_2(\sqrt5)$ is unramified, adjoining $\sqrt{-ab}$ adds no ramification.
At $31$, the Weil pairing gives $\mu_{31}\subset K_0$, so the ramification index is a multiple of $30$.
Thus $-ab$ has even order in the completion of $K_0$ for its discrete valuation.
As the residue characteristic is odd, adjoining its square root again adds no ramification.
The index at $2$ is therefore $62/\gcd(31,k_2)$.
At $31$ we allow $30$ and $930$, since $31\mid x$ gives multiplicative reduction.
These indices fit a ramification dataset as in \cite[\S2.1]{upper} with base index $2$, special primes $2,31$ and general multiplicative indices $1,2,31,62$.

\smallskip\noindent\textit{Combining the inequalities.}
Put $f_q=F_{\ell,q}(E_0)/2$ and, for even $x$, $g_q=F_{\ell,q}(E'_T)$.
Dividing \cite[(7)]{upper} by two for $E_0$ and using it in full for $E'_T$ gives
\begin{equation}\label{eq:two}
 \sum_q f_q\log q\le3R_\ell\log\pi,\qquad
 \sum_q g_q\log q\le6R_\ell\log\pi.
\end{equation}
For even $x$ we can also use $\log A-\log T\le\log2$, since $A\le B+C\le2T$.

Let $W=AB$ for even $z$ and $W=T$ for even $x$.
For nonnegative weights $u,v,s$ set
\[
 L_q=\max\bigl\{v_q(W)-u f_q-v g_q-s\bigl(v_q(A)-v_q(T)\bigr)\bigr\},
\]
where the maximum runs over admissible triples at $q$ and every term is evaluated on the same triple.
For even $z$ we take $v=s=0$ and omit the last two terms.
For the weights below, $L_q=0$ for all but finitely many $q$, as
we verify shortly. Since the actual triple is admissible, we have
\[
 v_q(W)\le u f_q+v g_q+s\bigl(v_q(A)-v_q(T)\bigr)+L_q.
\]
Multiplying by $\log q$ and summing gives
\begin{equation}\label{eq:bound457}
 \log W\le(3u+6v)R_\ell\log\pi+s\log2+\sum_q L_q\log q .
\end{equation}
The weights are nonnegative, so we may use \eqref{eq:two} and
$\log A-\log T\le\log2$. The last column bounds the right side
of \eqref{eq:bound457} strictly from above.
\[
\begin{array}{c|r|rrr|r}
 W&\ell&84u&84v&84s&\text{Upper bound}\\ \hline
 AB&19&1680&0&0&168.892\\
 B &31&28&38&24&123.661332\\
 C &31&57&21&8&122.173285
\end{array}
\]

\smallskip\noindent\textit{Verification of the bounds.}
The program \file{bounds457.py} enumerates the admissible triples at each required prime.
For example, when $z$ is even, $11\nmid AB$ and $\nu_{11}$ can be $7,14,21,28,35$.
Here $e=19$ and $m_{11}=2\nu_{11}$.
Formula~\eqref{eq:correction457} gives a minimum of $199/138$ for $f_{11}$ at $\nu_{11}=7$, so $L_{11}=-20\cdot199/138=-1990/69$.
This illustrates how a prescribed divisor of $z$ lowers the upper bound for $AB$.

Take $q_0=23$ for even $z$ and $q_0=67$ for even $x$.
For $q\ge q_0$ outside the prescribed divisors, the cap on $\nu_q$ is
$31$ and the indices are at most $19$ and $62$, respectively.
Hence $e<q-1$, so $v_q(e)=0$ and $a_q(e)=-b_q(e)=1/e$.
Both the admissible triples and the coefficients are therefore
independent of $q$. In each row $L_{q_0}=0$, so only primes below
$q_0$ and primes dividing the relevant $D_z$ or $D_x$ can contribute.

The file \file{records/bounds457.txt} gives the nonzero $L_q$ as rational numbers.
The program replaces $\pi$ by $22/7$ and bounds logarithms by the series in Appendix~\ref{app:cover}, using the lower endpoint for $\log q$ when $L_q<0$ and the upper endpoint otherwise.
For even $z$ the first row gives
$\log C\le\log2+\log(AB)<169.586$, whereas
$D_z\mid z$ implies $\log C\ge7\log D_z>172$.
For even $x$ the other two rows give $\log T<124$ in either order, contradicting $\log T>124$.

Independently, \file{crosscheck457.py} recomputes the maxima and
checks the bounds without logarithms. It substitutes $22/7$ for $\pi$,
exponentiates \eqref{eq:bound457} and takes $1000$th powers.
Rounding each exponent on the right upwards preserves the upper
bound even for negative exponents, since all bases exceed one.
Integer comparisons then give $2AB<D_z^7$ for even $z$ and
$T<(163/60)^{124}$ for even $x$, where $163/60=\sum_{j=0}^5 1/j!<e$.
\end{proof}

\Needspace{5\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:four}]
For $p\ge11$, Proposition~\ref{prop:intervals} leaves only $(r,s)=(4,5)$ with $w$ in the corresponding interval of Table~\ref{tab:rows}.
Theorem~\ref{thm:search} excludes all five possibilities.
For $p=7$, \cite[Theorem~1.1(i)]{lower} excludes the first three families in \eqref{eq:four}, and Theorem~\ref{thm:457} excludes the fourth.
\end{proof}

\appendix
\section{Construction of the five lists}\label{app:cover}

The sieve in Section~\ref{sec:sieve} takes a list of progressions as its input.
We prove that every solution in the five intervals occurs in one of these progressions.
The key point is that fixing $w$ determines the valuation of $z$ at every odd prime.
We use this information to bound the odd part of $y$ separately for each $w$.

\begin{proposition}\label{prop:cover}
Let $p$ and the positive odd integer $w$ lie in the ranges of Table~\ref{tab:rows}.
Assume the bounds of \cite[Theorem~4.1 and Corollary~4.3]{upper} and
the height inequalities with local correction terms given by
\cite[Corollary~3.3]{upper} in the cases specified below.
If $(x,y,z)$ satisfies \eqref{eq:main} and $|z|$ has odd part $w$, the list for $p$ contains a row $(z,g,A,D,N)$ and an index $0\le i<N$ such that $A+Di=|x|$ if $g=4$, or $A+Di=y$ if $g=5$.
\end{proposition}

\begin{proof}
In this appendix write $z=\pm2^a w$ and $y=2^b t$, where $t$ is odd and may have either sign.
Put $(X_0,X_1,X_2)=(x^4,|y|^5,|z|^p)$ and, for each prime $q$, let
\[
 \alpha_q=(v_q(X_0),v_q(X_1),v_q(X_2)),\qquad H_q=v_q(X_0X_1X_2).
\]
All three bases have absolute value greater than one by \cite[Lemma~1.2]{lower}.
They are pairwise coprime, and exactly one is even.
Hence $ab=0$ and the bounds \eqref{eq:caps} on $H_q$ give
$a\le\lfloor234/p\rfloor$ and $b\le46$.
If $b>0$, then $z^p\equiv x^4\equiv1\pmod{16}$.
Raising to the odd power $p$ permutes the eight units modulo $16$, so $z\equiv1\pmod{16}$.

\smallskip\noindent\textit{Bounding the odd part of $y$.}
Fix $z$ and $b$.
The largest of the three $X_j$ is the sum of the other two,
irrespective of the signs.
Let $s$ be the index of the smallest $X_j$ and $\varepsilon$ the index of the even one.
Knowing $s$ tells us which two powers differ by $X_s$, while knowing $\varepsilon$ restricts the valuations at $2$.
We consider all nine pairs $(\varepsilon,s)$ as $z$ and $b$ vary.

Our target is $u=5\log|t|=\sum_{q\ne2}\alpha_{q,1}\log q$, where we index the entries of $\alpha_q$ from zero.
For a fixed pair $(\varepsilon,s)$ we have several inequalities of the form
\begin{equation}\label{eq:weighted-sums}
 \sum_q f_{iq}(\alpha_q)\log q\le c_i .
\end{equation}
We first explain how to use them.
Let $\mathcal A_q$ be a finite set of triples containing $\alpha_q$.
For $k\ge0$ and nonnegative weights $\lambda_i$, the same at every prime, put
\[
 d_q=\max_{\alpha\in\mathcal A_q}
 \left(k\mathbf 1_{q\ne2}\alpha_1-\sum_i\lambda_i f_{iq}(\alpha)\right).
\]
We take a single maximum of the weighted expression, since all the
inequalities must hold at the same triple. Suppose that $d_q=0$ for
all but finitely many primes, as we verify below for the sets and
weights used here. At the actual triple we have
$k\mathbf 1_{q\ne2}\alpha_{q,1}\le\sum_i\lambda_i f_{iq}(\alpha_q)+d_q$.
Multiplying by $\log q$ and summing gives, by \eqref{eq:weighted-sums},
\begin{equation}\label{eq:delta}
 ku\le \sum_i\lambda_i\sum_q f_{iq}(\alpha_q)\log q+\sum_q d_q\log q
 \le \sum_i\lambda_i c_i+\sum_q d_q\log q .
\end{equation}
This is the argument of \cite[Lemma~3.5]{upper}.

Since $u\ge0$, a negative right side excludes the case even for $k=0$.
For $k>0$ we obtain an upper bound on $u$ by dividing by $k$.
At a prime dividing $w$, coprimality allows us to take $\mathcal A_q=\{(0,0,pv_q(w))\}$.
The maximum then has just one term, which can be negative.
This is how the factorization of $w$ can improve the bound or even exclude $w$ altogether.

\smallskip\noindent\textit{The inequalities.}
We describe the coefficients in \eqref{eq:weighted-sums}, giving the column numbers in \file{weights.json} for reference.
The elementary inequalities occupy columns $25$--$28$ and $45$--$48$.
Every positive $H_q$ is at least four, so \cite[Theorem~4.1(ii)]{upper} gives
$\sum_q H_q\log q=S_1(4)<921$.
Column $25$ uses the weaker upper bound $2115$.
For columns $26$--$28$ we take $2\alpha_{q,j}-H_q$ with $c_i=0$ for $j=0,1,2$.
Indeed, the two smaller powers are coprime integers greater than one, so their product exceeds their sum.
It follows that each $X_j$ is smaller than the product of the other two.

Let $r<r'$ be the indices other than $s$.
Since $|X_r-X_{r'}|=X_s\le\min(X_r,X_{r'})$, the ratio of the larger two powers in either order is at most two.
For columns $45$--$48$ take the coefficients $\alpha_{q,j}-\alpha_{q,j'}$ for
$(j,j')=(r,r'),(r',r),(s,r),(s,r')$, with respective bounds $\log2,\log2,0,0$.

The remaining inequalities follow by applying the height inequality with
local correction terms in \cite[(7)]{upper} to two curves from \cite[Lemma~3.1]{upper}.
The first treats all three powers symmetrically.
Since $x^4$ is a square, we can also use a second curve for which the odd part of the denominator of $j$ is $|t|^5w^{2p}$.
This gives a different comparison between the quantity we seek to bound and the known factor $w$.

\begin{enumerate}
\item For $E_0$ use $F=\Q(i,E_0[3])$ in columns $1$--$12$ and $F=\Q(i)$ in columns $13$--$24$.
For each field take the primes $11\le\ell\le53$ in increasing order.
Since $H_2\ge4$, we may put the even summand second and choose the overall sign so that the first is $-1$ modulo $4$.
This gives a semistable model over $\Q$.
The order $h_q$ of the reduced denominator of $j(E_0)$ is $2H_q$ for odd $q$ and $2(H_2-4)$ for $q=2$.
The denominator is divisible by $w^{2p}>125$, excluding all four exceptional $j$-invariants.
Thus \cite[Corollary~3.3(b)]{upper} applies even for $\ell=13$.

\item For columns $37$--$44$ use the square model $E$ for $z^p+(-y^5)=(x^2)^2$ over $F=\Q(E[12])$, taking the primes $17\le\ell\le43$ in increasing order.
With $D(n)=|n|/\gcd(64,n)$, the denominator is $D(z^p)^2D(y^5)$.
Its order is $h_q=B+2C$ at odd $q$ and $h_2=\max(0,B-6)+2\max(0,C-6)$ at $2$, where $(B,C)$ are the last two entries of the triple at that prime.
Again $w^{2p}$ divides the denominator, so it has an odd prime factor and exceeds $125$.
Since $\ell\ne13$, \cite[Corollary~3.3(c)]{upper} applies.
The opposite ordering of the summands occurs only in columns $29$--$36$, whose weights all vanish.
\end{enumerate}

For either curve take $m_q=h_q$ if $q\ne\ell$ and $\ell\nmid h_q$, and $m_q=0$ otherwise.
For $E_0$ over $\Q(i)$ set $m_2=0$ as well.
Even when $m_q=0$ the local correction must be included.
With $C_\ell$ as in \eqref{eq:correction457} and $R_\ell$ as in Section~\ref{sec:seven}, we use
\[
 f_{iq}(\alpha_q)=\frac{m_q-\max_e C_\ell(q,e,d(q,e),m_q)}{\rho},
 \qquad c_i=\frac{6R_\ell\log\pi}{\rho},
\]
where $\rho=2$ for $E_0$ and $\rho=1$ for the square model.
As in \eqref{eq:two}, we divide the entire inequality~(7) of \cite{upper} by $\rho$.
If no prime is selected, all $m_q$ vanish and the inequality still
holds. Indeed, $U_j\ge j+1$ and $b_q(e)\ge-1/e$, so for $m=0$
each summand in \eqref{eq:correction457} is at least
$(j+1)(1-1/e)\ge0$. Thus the left side of the inequality is nonpositive.

For each curve we take the ramification indices $e$ allowed for its reduction type in \cite[Lemma~3.4 and its proof]{upper}.
In particular, for $E_0$ at $2$ the proof gives
$e=2n/\gcd(n,H_2-4)$ with $n=3\ell$ or $\ell$ in the order of the fields above.
Suppose the curve has multiplicative reduction at a place $v$ of $F$ above $q\ne\ell$ and $\ell\mid h_q$.
After an unramified extension giving split reduction, the Tate
parameter has order $e(F_v/\Q_q)h_q$, a multiple of $\ell$, for the
discrete valuation assigning value one to a uniformizer.
Hensel's lemma gives the $\ell$-th roots of unity and an $\ell$-th root of the unit factor over a further unramified extension.
The $\ell$-torsion therefore adds no ramification.
Since $F/\Q$ is Galois of degree prime to $\ell$ by \cite[Proposition~3.2]{upper}, we may omit indices divisible by $\ell$ in these cases, including at $2,3$ for the square model and at $3$ for $E_0$ over $\Q(i,E_0[3])$.
At $q=\ell$ we retain the possible wild ramification.

We use $d(q,e)=d^*_q(e)=1+v_q(e)-1/e$, except that $d(2,2)=1$
for $E_0$ with good reduction at $2$, by the proof of
\cite[Lemma~3.4]{upper}.
The functions \file{indices} and \file{score} in \file{local\_terms.py} implement these choices, summing the correction at fixed $e$ before maximizing over $e$.
In computing $e b_q(e)=\max_{j\ge0}(ej-q^j)$ one may stop once $2^j>e$, since the successive differences $e-(q-1)q^j$ are then negative.

\Needspace{4\baselineskip}
\smallskip\noindent\textit{Which triples can occur?}
At every prime the entries are nonnegative integers, at most one is positive, and their sum satisfies \eqref{eq:caps}.
The first two entries are multiples of $4$ and $5$.
At $2$ the positive entry has index $\varepsilon$ and the last two entries are $5b,pa$.
At an odd prime the third entry is $pv_q(w)$.

To form tables before fixing $z$ we use strict upper bounds on the third entry times $\log q$.
At $2$ this product is at most $p\log|z|$, and elsewhere it is at most $p\log w$.
The first row below gives the bounds for $(p\log|z|,p\log w)$ from \cite[Corollary~4.3]{upper}, and the second gives the weaker bounds used in the calculation.
\[
\begin{array}{c|ccc}
 p&11&13&\ge17\\ \hline
 \text{Corollary 4.3}&(217.73,149.73)&(220.12,140.55)&(222.52,136.67)\\
 \text{Bounds used here}&(227,150)&(232,141)&(234,137)
\end{array}
\]
A positive third entry is a multiple of $p$.
For $p\ge17$ the common table allows every integer at least $17$ subject to the bounds just given.
This enlargement covers all three exponents $17,19,23$.

Once the sign of $z$ is fixed, we can also restrict the triples at odd primes $q<521$ with $q\nmid w$.
Take $m=q$, except that we take $m=25$ at $5$ because every residue modulo $5$ is a fifth power.
For each solution of $X^4+Y^5\equiv z^p\pmod m$, record which of $X,Y$ are divisible by $q$.
Keep a triple only if its positive entries agree with one of these patterns.
The reduction of $(x,y)$ supplies such a pattern.
Thus the resulting sets $\mathcal A_q$ contain the actual triples, and an empty set excludes the case.

\smallskip\noindent\textit{Evaluating the bound.}
For each of the three exponent ranges and nine choices $(\varepsilon,s)$, the entry \file{joint} in \file{weights.json} gives four vectors for $k=0,0,1,3$, in that order.
Each stores the integers $10^6\lambda_i$ with columns numbered from one.
The program checks nonnegativity and verifies that columns $24,26,29$--$36,38,39$ have weight zero in all $108$ vectors.
No optimality property of the weights is needed.

For $q\ge521$ the coefficients at a fixed triple agree with those at $521$ by \cite[Remark~3.5.1(ii)]{upper}, since $520>\max(3\cdot53,12\cdot43)$.
Before fixing the third entry, the bound involving $\log q$ can only reduce the set of triples as $q$ increases.
The program checks that all $108$ maxima at $521$ are nonpositive
before fixing the third entry. The zero triple gives equality.
Indeed, there $m_q=0$, $e=1$ and $d=0$ for each curve and auxiliary prime used here,
so each summand in \eqref{eq:correction457} is zero.
For $q\ge521$ with $q\nmid w$ this triple is still allowed, so $d_q=0$.

For each $q\mid w$ we look up the third entry $pv_q(w)$ in the table at
$\min(q,521)$. If it is absent, the valuation and height bounds already
exclude $w$. Otherwise we use the corresponding coefficient and
multiply by the actual $\log q$, even when $q>521$.
This leaves only the primes below $521$ and the prime divisors of $w$ in the final sum of \eqref{eq:delta}.

Enlarging any $\mathcal A_q$ can only increase the right side of \eqref{eq:delta}.
Thus we may test for negativity even before imposing all congruences or fixing the valuations at $2$.
For example, \file{cover.py} first tries the second vector for each $(\varepsilon,s)$, allowing all valuations at $2$ consistent with $\varepsilon$.
It discards $w$ at this stage only if all nine tests give negative upper bounds.

\smallskip\noindent\textit{From logarithms to integers.}
For each surviving choice of $(\varepsilon,s)$ take the smaller of
the two bounds on $u$ with $k>0$.
Rounding it upwards to $h_0/1000$ gives
\[
 |t|\le T_s=\left\lfloor\exp(h_0/5000)\right\rfloor .
\]
We describe the rounding because an underestimate could omit a solution.

Write each logarithm as $j\log2+\log v$ with $1\le v<2$.
For $r=v$ or $2$ put $t_0=(r-1)/(r+1)$.
Integrating the geometric series and bounding the tail gives
\[
 0\le\log r-2\sum_{i=0}^{21}\frac{t_0^{2i+1}}{2i+1}
 \le\frac{2t_0^{45}}{45(1-t_0^2)} .
\]
These rational bounds enclose the logarithms of the primes and of $22/7$ between consecutive multiples of $10^{-6}$.
Use $\pi<22/7$ and upper endpoints in $\sum_i\lambda_i c_i$, rounding the sum up to a multiple of $10^{-17}$.
Rounding each $f_{iq}$ down to a multiple of $10^{-5}$ increases or preserves $d_q$ because $\lambda_i\ge0$.
Use the upper endpoint for $\log q$ if the computed maximum is nonnegative and the lower endpoint otherwise.
The strict upper limits on valuations times $\log q$ also use the lower endpoint, so they can only admit extra triples.

Let $S=10^{40}$.
The same series certifies $\log(n/S)<1/5000<\log((n+1)/S)$ for the integer $n$ in \file{odd\_part\_limits}.
Starting with $L_0=U_0=S$, set
\[
 L_{j+1}=\lfloor nL_j/S\rfloor,\qquad U_{j+1}=\lceil(n+1)U_j/S\rceil .
\]
By induction $L_j\le S\exp(j/5000)\le U_j$.
The program checks that $\lfloor L_j/S\rfloor=\lfloor U_j/S\rfloor$ for $0\le j\le282\,417$ and that every $h_0$ used lies in this interval.
To verify the upper endpoint it suffices to use the fourth vector
in each group, since the smaller of two bounds cannot exceed the
one from this vector.
In \file{test\_cover.py} we maximize before fixing the third entry or imposing congruences and omit the nonpositive terms for $q\ge521$.

\smallskip\noindent\textit{Combining the orders.}
Put $Z=z^p$ and $Y=|y|^5$.
If $s=0$ then $|Z|/2\le Y\le2|Z|$.
If $s=1$ then $Y\le|Z|$, which rules out $z<0$ since then $Y=x^4+|Z|$.
If $s=2$ then $Y\ge|Z|$.
Use each upper bound on $Y$ to decrease $T_s$ if possible, and discard the choice if $(2^bT_s)^5$ is below the required lower bound.
For fixed $z,b$ a solution need satisfy only one of these alternatives.
We therefore take $T$ to be the \emph{largest} remaining $T_s$, discarding $z,b$ if none remains.

\smallskip\noindent\textit{The progressions.}
Put $V=(2^bT)^5$.
Each solution with the given $z,b$ occurs in both of the following enumerations.
\begin{enumerate}
\item List $y=2^bt$ for odd $t$ with $-T\le t\le T$ and $(2^bt)^5\le Z-16$.
The last inequality follows from $x^4\ge16$.
Since the fifth power is increasing, the $y$ form a single progression of step $2^{b+1}$ if the list is nonempty.
\item List positive integers $X$ satisfying
\[
 \max(16,Z-V)\le X^4\le Z+V,\qquad
 X^4\equiv Z-2^{5b}\pmod{2^{5b+1}} .
\]
Indeed, $X=|x|$ lies in the interval because $|y|^5\le V$, and the congruence expresses $v_2(Z-X^4)=5b$.
\end{enumerate}
For $b=0$ the congruence fixes the parity of $X$.
For $b>0$ start with the odd class modulo $2$ and test both lifts of each root of $X^4\equiv Z\pmod{2^j}$.
Continue with the roots modulo $2^{j+1}$ until $j=5b$, when we keep exactly the lifts that fail modulo $2^{j+1}$.
Intersect each resulting class with the closed interval for $X$.
Integer roots are checked by consecutive powers, using
$\lfloor\sqrt[5]{-n}\rfloor=-1-\lfloor\sqrt[5]{n-1}\rfloor$ for $n\ge1$.

If either enumeration is empty, the case is excluded, since a
solution would occur in both.
Otherwise we may keep the enumeration with fewer terms, choosing $X$ in a tie.
The program \file{cover.py} applies this construction to all $431\,718$ pairs $(p,w)$ in Table~\ref{tab:rows}, allowing both signs of $z$ and all admissible valuations.
It compares the resulting rows, including multiplicities, with the five lists used in Section~\ref{sec:sieve}.
The counts in \file{records/cover.txt} agree with Table~\ref{tab:rows}.
\end{proof}

\raggedright
\def\UrlBreakPenalty{0}
\bibliographystyle{unsrt}
\bibliography{references}
\end{document}